\documentclass[11pt,letterpaper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[margin=1.12in,top=1in,bottom=1.06in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{newtxtext}
\usepackage{amsmath,amsthm,newtxmath}
\usepackage{microtype,booktabs,xcolor,enumitem,fancyhdr}
\definecolor{link}{HTML}{005B68}
\usepackage[colorlinks=true,urlcolor=link,citecolor=link,linkcolor=link,
 pdftitle={Predicting linked choices from small menus},
 pdfauthor={Joshua Nunley},pdfkeywords={random utility, choice probabilities, rank marginals, sample complexity, voting}]{hyperref}
\newcommand{\ind}{\mathbf 1}
\newcommand{\E}{\mathbb E}
\newcommand{\tv}{\operatorname{TV}}
\newcommand{\Lone}{\ell_1}
\newcommand{\lab}[1]{\par\smallskip\noindent\textbf{#1}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{lemma}[theorem]{Lemma}
\setlist{leftmargin=*,topsep=4pt,itemsep=2pt,parsep=0pt}
\allowdisplaybreaks[1]
\title{\vspace{-3em}\LARGE\bfseries Predicting linked choices from small menus}
\author{Joshua Nunley}
\date{\small 21 December 2026\vspace{-1em}}
\begin{document}
\maketitle
\begin{abstract}
A voter answers $t$ questions using one strict ranking of $n$ names. Each question asks for a favorite from a menu that may depend on earlier answers. How many names must appear together in the data to predict the joint answers? For arbitrary ranking laws, the minimum number for total variation error $0<\epsilon\le1/4$ is of order $\min\{n,\sqrt{n(t+\log(1/\epsilon))}\}$. The upper bound uses exact answer probabilities for the same policy restricted to small sets. The lower bound allows the joint absolute ranks of the selected names. For one question, the upper bound estimates the whole choice distribution without a logarithmic penalty in the number of names.

With fresh voters, fix the policy before sampling and require success probability $2/3$. Write $L=t+\log(1/\epsilon)$. If each observation covers at most $k$ names, with $C\sqrt{nL}\le k\le cn$, the log sample complexity is of order $nL/k$ for one fixed event and $nL/k+t\log n$ for the full distribution. Thus one choice at fixed accuracy needs order $\sqrt n$ names with exact probabilities and order $n/\log n$ with polynomially many voters. We also determine exact identification cutoffs and apply the bounds to approval support and the winner of a future Plurality election.
\end{abstract}

\noindent\small OpenAI Codex developed the results and proofs and drafted this manuscript under the author's direction. Section~\ref{sec:scope} specifies its role and the limits of the verification.\normalsize

\section{What one voter's answers reveal}\label{sec:intro}

A voter chooses $a$ over $b$. If both withdraw, will the same voter choose $c$ over $d$? Separate choice shares can leave this question open even when every menu has been surveyed. Consider Fishburn's four-name example \cite{fishburn,turansick}. Each row below is a population, split equally between its two strict orders, with the favorite written first.
\[
\begin{array}{ccc}
 &\text{first half}&\text{second half}\\
\text{I}&abcd&badc\\
\text{II}&abdc&bacd
\end{array}
\]
The first pair always outranks the second, and the order within either pair is fair. Every menu has the same winner shares in both populations. Among voters choosing $a$ over $b$, everyone in I chooses $c$ over $d$ and everyone in II chooses $d$ over $c$.

The data we study can retain the link between answers on a small set of names. We ask how far that link extends. The first question might concern all declared candidates, the second a field after withdrawals, and the third a runoff selected from the two answers. Our target is the distribution of the entire sequence for one new voter. It includes probabilities of events that depend on several answers. For instance it distinguishes the populations above by the answers to just two pair queries.

\subsection{Experiments}

There are $n\ge2$ names and an arbitrary distribution on their strict rankings, also called a random utility model. A \emph{policy} asks $t\ge1$ questions on one ranking. It specifies a nonempty menu after each possible history of fewer than $t$ answers. The answer is the highest ranked name in that menu. Names and questions can recur. Write $P$ for the distribution of the ordered answers, or \emph{transcript}. A deterministic policy suffices for our proofs. One can also condition on an independent policy seed when the corresponding data are available.

The \emph{order} $k$ of a source is the maximum number of names it links on one voter. We distinguish three types, listed from least to most informative.
\begin{enumerate}
\item \textbf{Restricted answers.} On a set $U$ of at most $k$ names, run the original policy on the answers so far. Intersect each menu it requests with $U$. Stop on an empty intersection, recording an abort. The policy sees the names of the winners. It does not get to redesign its questions on being told $U$.
\item \textbf{Relative ranks.} Observe the order on $U$.
\item \textbf{Absolute ranks.} Observe the positions in the full ranking of the names in $U$, jointly and with their labels.
\end{enumerate}
In the exact experiment the input is the distribution of these observations for every such $U$. In the sampled experiment each observation comes from an independent voter. The analyst selects $U$ before seeing anything from this voter, possibly using all earlier observations. This order of operations still allows adaptivity in the policy itself.

For rank tables of size exactly $k$, smaller tables follow by summation. A winner distribution on a menu need not determine the winner distribution on a submenu. Our first source includes \emph{all sizes up to} $k$. At order zero we have no information about the ranking.

We use $\tv(P,Q)=\frac12\sum_x|P(x)-Q(x)|$, the maximum discrepancy on an event. Throughout the main results $0<\epsilon\le1/4$, logarithms are natural and
\[
 L=t+\log(1/\epsilon),\qquad K(n,L)=\min\{n,\sqrt{nL}\}.
\]
All order statements have absolute constants. We measure names per observation and the number of observations. Computing time and table storage are unrestricted.

\subsection{Main results}

\begin{theorem}[Exact probabilities]\label{th:exact}
For each of the three sources the smallest order that guarantees prediction of $P$ to TV error $\epsilon$, uniformly over policies and ranking laws, is $\Theta(K(n,L))$. The upper bound uses restricted answers alone. Any two laws with identical such data at the sufficient order have transcript laws at distance at most $\epsilon$.
\end{theorem}

Thus if all policies' data are supplied together one can also output one ranking law for all targets. Take any compatible law, which exists by assumption. The same holds for a collection of relative or absolute rank tables.

\begin{theorem}[Fresh voters]\label{th:sample}
Fix the policy, and where applicable the event, before sampling. Require success probability at least $2/3$ for each target and ranking law. There are constants $C$ sufficiently large and $c>0$ sufficiently small such that for
\begin{equation}\label{eq:regime}
             C\sqrt{nL}\le k\le cn
\end{equation}
the worst-case numbers of observations have the following orders.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Target & Number of independent voters\\ \midrule
One event, additive error $\epsilon$ & $\exp(\Theta(nL/k))$\\
Whole law, TV error $\epsilon$ & $\exp(\Theta(nL/k+t\log n))$\\
\bottomrule
\end{tabular}
\end{center}
The upper bounds use restricted answers and hold up to $k=n$ if $k\ge C\sqrt{nL}$. The lower bounds allow absolute ranks and adaptive choice of sets across voters. Ordered top lists suffice as hard policies. A hard event is inclusion of a specified name.
\end{theorem}

These are estimates up to constants in the exponent. In particular, at fixed accuracy and $t=1$, polynomial sample complexity requires $k=\Omega(n/\log n)$ and is attainable with $k$ of that order. For orders below the window in~\eqref{eq:regime} one uses monotonicity for the necessity. With a fixed multiple of $\sqrt n$ names, even estimating one probability can require exponentially many voters in $\sqrt n$.

\lab{One menu.}
For a menu of size $s$ the ordered first $t$ names, $1\le t\le s$, are obtained by repeatedly removing the last winner. On restrictions we need only the first $t$ names of each small submenu, or the entire order on a shorter one. If a history is inconsistent, complete the policy arbitrarily with nonempty menus. For $t=1$ the data reduce to ordinary winner shares.

\begin{theorem}[A specified menu]\label{th:fixed}
For $2\le s\le n$ and $1\le t\le s$, the order of exact relative tables or small-submenu lists needed for TV error $\epsilon$ is $\Theta(K(s,L))$. For absolute tables the answer is $\Theta(K(m,L))$ with
\[
                   m=\min\{s,n-s+t\}.
\]
Taking the worst menu gives the rate of Theorem~\ref{th:exact} for $t\le n$.
\end{theorem}

For example, the winner of the full field is visible in the one-name position tables. With $b$ withdrawals one need only know the first $b+1$ occupants. In contrast, deleting about half the field can make one specified name's winning probability hard. Sections~\ref{sec:cutoff} and~\ref{sec:lists} give the precise zero-error thresholds. Section~\ref{sec:decisions} treats decisions and outcomes after withdrawals. Appendix~\ref{sec:finite} explains the different effect of a small electorate known exactly.

\subsection{What changes from one-choice learning}\label{sec:prior}

Chierichetti, Kumar and Tomkins \cite{oracle} studied the number and size of queries needed to reconstruct a choice oracle. Chierichetti, Giacchini, Kumar, Panconesi and Tomkins \cite{small} study learning from small slates. Their Theorems 3 and 12 give an upper bound of order $\sqrt{n\log(1/\epsilon)}$ for coordinate accuracy and the matching $\sqrt n$ scale at constant accuracy. Their Theorem 5 gives an $\Lone$ guarantee at order $\sqrt{n\log(n/\epsilon)}$. Their Theorem 9 and Corollary 10 already give a degree versus coefficient tradeoff and a simulation for a predetermined coordinate, including polynomial cost at order $n/\log n$ for constant accuracy. Their earlier work \cite{fixed} studies fitting from fixed-size slates. Other related questions concern items hidden under uniform small-menu choices \cite{hidden} and the bit cost of sketching many choice probabilities \cite{sketch}.

Two features matter here. First, we estimate the whole law without inserting a factor for the number of possible answers in the approximation error. The key is a bound on how many proposed paths can face a given number of rivals on one ballot. It applies when later menus depend on the \emph{names} of earlier winners. Second, the same construction leads to one bounded signed observation from a small set chosen before the winners are known. We obtain matching sample exponents even against an analyst who can see absolute ranks. Our sampled guarantee is for one policy specified in advance. It makes no simultaneous promise for all policies after preprocessing.

The Boolean approximation and indistinguishability tradeoffs behind the lower bounds have substantial precedents. In particular Huang and Viola \cite{hv} already obtain the symmetric-function exponent and use a random embedding into coordinates. We give the threshold argument needed here and explain the transfer to ranked names. The order of magnitude for one Boolean event and the embedding method themselves are prior work. Estimation from incomplete binary observations also has a close analogue in population recovery \cite{psw,dos}. Here an analyst selects a set and may observe only the favorite answers on it.

Identification from choice shares and joint choice has a broader literature \cite{turansick,swaps,correlated}. Our policy always uses the same ranking. Small-menu shares can sometimes identify a link directly. The probability that $i$ is first and $j$ second on a menu is the increase in $j$'s share after removing $i$. Fishburn's example already prevents a corresponding general claim for the top three.

A separate voting problem asks how well linked ranks support a lottery approximating maximum cardinal welfare \cite{joint}. This paper has no cardinal utilities. A sufficiently accurate transcript law recovers support probabilities for many decisions at once. The converse for a particular decision requires its own construction.

\section{Recovering the distribution without counting all labels}\label{sec:kernel}

Partition the names into $N$ nonempty blocks. A restriction now keeps a union of blocks. Singletons will suffice for exact probabilities. Larger blocks let us control the statistical cost. Fix one complete ranking for the next two lemmas.

\subsection{Count each rival once}

Consider a proposed named transcript $x=(x_1,\ldots,x_t)$. Its menus are determined by its prefixes. Write $W$ for the set of blocks containing its proposed winners. Call $x$ \emph{consistent} if running the policy restricted to $W$ returns $x$. Let $J$ consist of all blocks containing some available name ranked ahead of the proposed winner at some step on this path. Write $w=|W|$ and $j=|J|$. For a consistent proposal the two sets are disjoint.

\begin{lemma}[Restrictions and multiplicity]\label{lem:paths}
An inconsistent proposal occurs on no restriction. A consistent one occurs exactly on the block sets $U$ satisfying $W\subseteq U$ and $U\cap J=\varnothing$. Thus the number of sets of size $w+r$ returning this transcript is $\binom{N-w-j}{r}$. The only consistent transcript with $j=0$ is the full answer. For each $j$, at most
\begin{equation}\label{eq:count}
                       v(j)=\binom{j+t-1}{t-1}
\end{equation}
consistent transcripts have that value of $j$.
\end{lemma}

\begin{proof}
Any run returning $x$ includes the proposed winners and excludes every block that beats one of them. It still returns $x$ after reducing to $W$. Conversely, starting with a consistent proposal, any enlargement avoiding $J$ gives the same answers step by step. This proves the first claims, including the count by choosing $r$ safe blocks.

To encode a consistent proposal start with all blocks. At step $i$ remove permanently each still present block containing a name in the current menu that outranks $x_i$. Record just the number newly removed. No winning block is removed, and the counts sum to $j$.

For decoding, earlier answers determine the menu. Order the remaining eligible blocks by their best available names. Remove the recorded number from the front, and report the next block's best available name. Keep its block. Consistency ensures that this name is $x_i$, even if some other member of that block answers a later question. The counts thus determine the transcript. They are a weak composition of $j$ into $t$ parts, giving~\eqref{eq:count}.
\end{proof}

With singletons and successive removal on the full menu, equality holds for $0\le j\le N-t$. Each increasing subsequence of length $t$ ending at position $t+j$ contributes once.

\subsection{A nonnegative estimate before averaging}

\begin{lemma}[Recovery]\label{lem:recover}
Let $p$ be a polynomial of degree at most $D$ satisfying
\begin{equation}\label{eq:tail}
 p(0)=1,\quad p(j)\ge0\ (0\le j<N),\qquad
 \sum_{j=1}^{N-1}v(j)p(j)\le\eta .
\end{equation}
Using restrictions to at most $t+D$ blocks, one can determine a measure $M$ on named transcripts satisfying $M\ge P$ coordinatewise and $\sum_xM(x)\le1+\eta$. Its normalization has TV error at most $\eta/(1+\eta)$. Any two compatible answer laws are within $\eta$ in TV.
\end{lemma}

\begin{proof}
On each ballot place mass $p(j)$ on every consistent proposal. Lemma~\ref{lem:paths} bounds the extra mass by $\eta$ and puts one unit on the true answer. Take the expectation to obtain $M$.

Here is how to read it from the tables. For each $w$ expand in the binomial basis,
\[
 p(N-w-u)=\sum_{r=0}^D c_{wr}\binom ur .
\]
These polynomials form a basis because their degrees are $0,\ldots,D$. For a named transcript $x$, the number $w$ is known from $x$ itself. Let $T_U(x)$ be its probability on the restriction to the blocks $U$, with aborts contributing zero. Then
\begin{equation}\label{eq:read}
                  M(x)=\sum_{r=0}^D c_{wr}\!
                       \sum_{|U|=w+r}T_U(x).
\end{equation}
Indeed on a consistent ballot the inner count is $\binom ur$ for $u=N-w-j$ and otherwise it vanishes. There is no need to match individual voters across tables.

If $a=\sum_x M(x)$, the normalization contains $P/a$ coordinatewise. Its distance from $P$ is at most $1-1/a$. For two compatible laws $P,P'$, the mass of their pointwise maximum is $1+\tv(P,P')$ and is at most $a$.
\end{proof}

\lab{Six names by hand.}
Take one question, singletons, $N=6$ and $D=4$. The polynomial
\[
 p(x)=\left(\frac{1/6+(5-2x)/14+5(3x^2-15x+10)/168}{23/28}\right)^2
\]
has grid values $(529,81,0,16,9,9)/529$. In~\eqref{eq:read}, multiply the total share of a given name over menus of sizes $1,2,3,4,5$ by the corresponding entries of
\[
                        (9,0,7,-30,150)/529
\]
and add. For the second-ranked name on a fixed ballot there are four safe companions. Its mass is $(9+7\binom42-30\binom43+150)/529=81/529$. For the favorite the mass is one. The total is $28/23$, so normalization gives TV error at most $5/28$. This illustrates the method even where a different experiment, such as observing absolute positions, can answer the same question exactly.

\subsection{The polynomial and its degree}\label{sec:hahn}

We give the details because the particular weight in~\eqref{eq:count} controls the dependence on $t$. For real $x$, interpret $\binom{x}{i}$ as a polynomial with leading coefficient $1/i!$. Write $\Delta$ and $\nabla$ for the forward and backward differences. For $0\le i<N$ put
\[
 F_i(x)=\binom{x+t-1}{t+i-1}\binom{x-N}{i},\qquad
 H_i(x)=\frac{\Delta^i F_i(x)}{v(x)} .
\]
These are Hahn polynomials up to normalization \cite{dlmf}. At $-1,\ldots,1-t$, the first binomial vanishes in all the shifts used in the numerator. Division therefore gives a polynomial of degree $i$. Differencing the leading term and evaluating at zero give
\[
 c_i=[x^i]H_i=\frac{(t+2i-1)!(t-1)!}{(t+i-1)!^2 i!},
 \qquad H_i(0)=(-1)^i\binom{N-1}{i}.
\]
Only the shift by $i$ survives at zero. For every polynomial $g$, shifting indices gives
\begin{equation}\label{eq:parts}
 \sum_{x=0}^{N-1}v(x)H_i(x)g(x)
 =(-1)^i\sum_{x=i}^{N-1}F_i(x)\nabla^i g(x).
\end{equation}
Indeed $F_i$ vanishes at $0,\ldots,i-1$ and $N,\ldots,N+i-1$, exactly the two boundary strips. The right side vanishes for $\deg g<i$. Taking $g=H_i$ replaces its backward difference by $c_i i!$. The remaining sum is the convolution
\[
 \sum_{x=i}^{N-1}\binom{x+t-1}{t+i-1}\binom{N-x+i-1}{i}
       =\binom{N+i+t-1}{t+2i}.
\]
One can count a subset of size $t+2i$ by the position $x+t$ of its $(t+i)$th member. Thus for $h_i=\sum_x v(x)H_i(x)^2$ and $b_i=H_i(0)^2/h_i$,
\begin{align}
 h_i&=c_i i!\binom{N+i+t-1}{t+2i},\nonumber\\
 b_i&=(t+2i)\frac{(t+i-1)!^2}{(t-1)!\,i!^2}
             \frac{(N-1)!^2}{(N-1-i)!(N+i+t-1)!}.\label{eq:b}
\end{align}

Write $Q_i=H_i(0)H_i/h_i$. The $H_i$ form an orthogonal basis on the $N$ grid points. The point indicator of zero has expansion $\sum_{i=0}^{N-1} Q_i$ since $v(0)=1$. Evaluating at zero gives $\sum_i b_i=1$. For $0\le d<N$, let
\begin{equation}\label{eq:square}
 K_d=\sum_{i=0}^d b_i,\qquad
 p(x)=\left(\frac{\sum_{i=0}^d Q_i(x)}{K_d}\right)^2.
\end{equation}
This gives $p(0)=1$. The weighted sum of $p$ on the entire grid is $1/K_d$ by orthogonality. The excess mass in~\eqref{eq:tail} is precisely $1/K_d-1$.

\begin{lemma}[Endpoint tail]\label{lem:degree}
For $t-1\le d<N$,
\[
 1-K_d\le 12\cdot16^{t-1}\exp(-d^2/(4N)).
\]
In particular for $0<\eta\le1/4$ set
\begin{equation}\label{eq:degree}
 d=\left\lceil 2\sqrt{N\log\big(12\cdot16^{t-1}(1+\eta)/\eta\big)}\right\rceil,
 \qquad D=2d .
\end{equation}
Whenever $t+D<N$, \eqref{eq:square} satisfies~\eqref{eq:tail}.
\end{lemma}
\begin{proof}
Set $u=t-1$. The product form of~\eqref{eq:b} is
\[
 b_i=\frac{2i+u+1}{N+i+u}\ \frac1{u!}
       \prod_{r=0}^{u-1}\frac{(i+r+1)^2}{N+i+r}
       \prod_{r=0}^{i-1}\frac{N-r-1}{N+r}.
\]
The last product is at most $\exp(-i^2/(2N))$ since each factor is at most $\exp(-(2r+1)/(2N))$. For $i\ge t$ put $z=i^2/(4N)$. The first product is at most $(16z)^u$, so $z^u/u!\le e^z$ yields
\[
                      b_i\le (3i/N)16^u e^{-z}.
\]
For $a_i=e^{-i^2/(4N)}$, we have $a_{i-1}-a_i\ge (2i-1)a_i/(4N)\ge i a_i/(4N)$. Summing gives the bound. In~\eqref{eq:degree} the logarithm is at least $t$, so $d\ge t-1$ in the stated range. The bound is at most $\eta/(1+\eta)$, as required.
\end{proof}

\lab{Completing the upper bounds.}
Take $\eta=\epsilon$ and singletons. If $t+D\ge N$ read all $N$ blocks. Otherwise apply Lemmas~\ref{lem:recover} and~\ref{lem:degree}. In either case the order is $O(K(N,L))$. Take $N=n$, or $N=s$ on one specified menu.

With absolute tables there is another option on a specified menu. Use only the first $N=n-s+t$ \emph{slots}. Their occupants include at least $t$ eligible names. For any fixed set of slots, each possible assignment of occupants is an entry in the corresponding table of named positions. Hence the data give the law of these assignments. On a fixed ballot run successive choice on the eligible occupants in the retained slots, aborting on exhaustion. Lemma~\ref{lem:paths} applies to occupied slots on that ballot. The names occupying the slots can vary across ballots, but every completed list uses exactly $w=t$ slots. Formula~\eqref{eq:read} needs only $w$ and the law of the returned names for each set of slots. This proves the second upper bound in Theorem~\ref{th:fixed}. A sample of specified names' positions would not in general reveal the occupants of specified slots.

\section{Rank tables that hide a pivot}\label{sec:lower}

We transfer the approximate degree of a threshold to the position of a candidate. For $h$ bits write $|x|$ for the number of ones and set $f(x)=\ind\{|x|<t\}$. For $1\le t\le h/2$ and $0<\delta\le1/3$, its uniform $\delta$-approximate degree over the reals is
\begin{equation}\label{eq:degree-lower}
             \Theta\big(\min\{h,\sqrt{h(t+\log(1/\delta))}\}\big).
\end{equation}
This follows from Paturi's characterization at constant error \cite{paturi} and de Wolf's Theorem~1 \cite{wolf} in the range $2^{-h}\le\delta\le1/3$. Below $2^{-h}$ use monotonicity and the exact degree upper bound $h$. Bounded $h$ follows by nonconstancy.

\begin{lemma}[Two bit laws]\label{lem:bits}
If the degree in~\eqref{eq:degree-lower} is at least $d\ge1$, two distributions on $h$ bits agree on every set of fewer than $d$ coordinates and differ by more than $2\delta$ on the probability of $|x|<t$.
\end{lemma}
\begin{proof}
Let $V$ be the restrictions to the cube of polynomials of degree below $d$. By finite-dimensional norm duality, the uniform distance of $f$ from $V$ is the maximum of $\sum_x a(x)f(x)$ subject to $\sum_x|a(x)|\le1$ and $a\perp V$. This maximum exceeds $\delta$. A maximizer has norm one by scaling, and its signed sum is zero since $V$ contains constants. The laws $|a|+a$ and $|a|-a$ give the gap. Indicators of patterns in fewer than $d$ bits belong to $V$, proving agreement. One can take rational laws by choosing an extreme optimizer in the finite rational linear program.
\end{proof}

\lab{Absolute positions.}
Assign each bit to a pair consisting of a menu name and an outside twin. Reserve $h$ early slots, a slot for an eligible pivot, then $h$ late slots. Pair $i$ fills slots $i$ and $h+1+i$ in one-based indexing. Its menu name is early precisely when its bit is one. Put all remaining names last. There are exactly $|x|$ eligible names ahead of the pivot, so it makes the top $t$ exactly on $f=1$. Observing the positions of $k$ specified names reads at most $k$ bits.

For the specified menu take $h=\min(s-1,n-s)$. If $m=\min(s,n-s+t)\ge4t$, then $h\ge m-t\ge3m/4$. Apply Lemma~\ref{lem:bits} with $\delta=\epsilon$. Matching tables and a gap greater than $2\epsilon$ preclude a common estimate even of the inclusion probability. This gives $\Omega(K(m,L))$.

If $m<4t$ and $t\ge2$, fix $t$ menu names in the first $t$ slots. Compare uniform permutations of opposite parity in those slots. The two output lists have disjoint supports. Every position table of order below $t-1$ agrees by interchanging two unseen names. For $t=1$ and bounded $m$, two distinct deterministic favorites rule out order zero.

\lab{Relative positions.}
Use a pivot and $h=s-1$ rivals, with the one-bits preceding the pivot. Conditional on the bits, order the groups above and below it independently and uniformly. Put outsiders last. Any specified relative order depends in distribution only on the inspected bits by uniform restriction. This uses the one-choice construction of \cite[Theorem~12]{small} with a threshold in place of the test for no preceding rival. For $s\ge4t$ Lemma~\ref{lem:bits} applies. Otherwise use the preceding parity argument or the two deterministic winners. Small-submenu lists are functions of relative orders.

For the worst menu take $s=\lceil n/2\rceil$ when $t\le n/8$ and the full menu for $n/8<t\le n$. In the latter case use the parity argument directly for $t\ge2$. If $t>n$, pad the full list to length $t$ with repetitions. This proves the lower bounds of Theorems~\ref{th:exact} and~\ref{th:fixed}.

\section{Buying one bounded observation}\label{sec:samples}

Exact inversion can assign large opposite weights to two neighboring source sizes. We want the contribution from a single sampled voter to be bounded. The main difficulty is that the winners on this voter are still unknown when we select the set of names. We use a partition into blocks and require an extra sample of safe blocks.

\subsection{How to choose the blocks}

Write $R=nL/k$. Suppose $C\sqrt{nL}\le k\le n$. Set $\eta=\epsilon/8$ and
\[
        N=\big\lceil A(n/k)^2L\big\rceil,\qquad A=10^4 .
\]
Partition the names as equally as possible into $N$ nonempty blocks. Use~\eqref{eq:degree} for $d,D$. Increasing $C$ if necessary gives
\begin{equation}\label{eq:blocks}
 N\le n,\quad D=\Theta(\sqrt{NL})=\Theta(R),\quad
 t+2D\le N/2,\quad (t+2D)\lceil n/N\rceil\le k .
\end{equation}
Indeed $C\ge200$ gives $A(n/k)^2L\le n/4$. The logarithm in~\eqref{eq:degree} is between $L$ and $4L$, since it equals $\log(12(8+\epsilon))+(t-1)\log16+\log(1/\epsilon)$. Thus $D\le10\sqrt{NL}$ and $D^2\ge Nt$. Also $N\ge A L$, so $t+2D\le21\sqrt{NL}\le N/2$. Multiplication by $\lceil n/N\rceil\le2n/N$ gives at most $42k/\sqrt A$.

Return to a single ballot. With $M_w=N-w$, change the mass of each consistent transcript from $p(j)$ to
\begin{equation}\label{eq:multiplier}
     p(j)\frac{\binom{M_w-j}{D}}{\binom{M_w}{D}} .
\end{equation}
The extra factor is one at $j=0$ and between zero and one elsewhere. The new mean measure still dominates the truth and has excess mass at most $\eta$.

\subsection{From polynomials to subsets}

For $1\le w\le t$ write
\[
 p(M_w(1-z))=\sum_{i=0}^D a_{wi}z^i .
\]
We need a bound independent of the number of labels.
\begin{lemma}[Coefficient bound]\label{lem:coeff}
For each $w$, $\sum_i|a_{wi}|\le(8e)^D$. Expression~\eqref{eq:multiplier} equals
\begin{equation}\label{eq:occ}
 \sum_{r=D}^{2D} c_{wr}\frac{\binom{M_w-j}{r}}{\binom{M_w}{r}},
 \qquad \sum_r |c_{wr}|\le (8e)^D .
\end{equation}
\end{lemma}

\begin{proof}
Interpolate at $z_i=\lfloor iM_w/D\rfloor/M_w$ for $0\le i\le D$. Since $M_w\ge2D$ the consecutive gaps are at least $1/(2D)$. The inputs $M_w(1-z_i)$ are integers in $[0,N-1]$. Thus the absolute values there are at most one by~\eqref{eq:tail}. Each Lagrange numerator has sum of absolute coefficients at most $2^D$ by multiplying its $D$ linear factors. The denominator at node $i$ has magnitude at least $i!(D-i)!/(2D)^D$. Summing gives $2^D(2D)^D2^D/D!\le(8e)^D$.

For a fixed $W$ draw a uniform $D$-subset of its complement, then draw $i$ more times independently with replacement from the entire complement. The probability of all draws being safe is the extra factor in~\eqref{eq:multiplier} times $z^i$, where $z=(M_w-j)/M_w$. Conditional on its size $r$, the union is a uniform $r$-subset by symmetry. It starts at size $D$ and moves from $r$ to $r+1$ on the next draw with probability $(M_w-r)/M_w$. The resulting probabilities give a convex expansion of each term. Mixing with the signed $a_{wi}$ gives~\eqref{eq:occ} and cannot increase the coefficient sum in absolute value.
\end{proof}

\subsection{Using the observed winners}

To simulate one term $(w,r)$ of~\eqref{eq:occ}, draw a uniform set of $w+r$ blocks. Observe the restricted answers. Keep the answer only on completion with exactly $w$ distinct winning blocks. For a particular consistent transcript with that many winning blocks the chance of seeing it is, by Lemma~\ref{lem:paths},
\[
 \frac{\binom{M_w-j}{r}}{\binom N{w+r}}
 =\frac{1}{F_{wr}}\frac{\binom{M_w-j}{r}}{\binom{M_w}{r}},
 \qquad F_{wr}=\frac{\binom Nw}{\binom{w+r}w}\le (N/D)^w .
\]
The inequality follows by comparing factors and using $r\ge D$. This is the role of the extra sample in~\eqref{eq:multiplier}.

\begin{proposition}[A single observation]\label{prop:draw}
Put $B=\sum_{w,r}|c_{wr}|F_{wr}$. Draw $(w,r)$ with probability $|c_{wr}|F_{wr}/B$. On a kept transcript $x$ return the vector $Y=B\,\operatorname{sign}(c_{wr})\,e_x$, where $e_x$ is the coordinate unit vector. Return zero otherwise. Then
\[
 \E Y\ge P,\qquad \|\E Y-P\|_1\le\eta,\qquad
 \|Y\|_1\le B\le e^{6D}.
\]
\end{proposition}
\begin{proof}
At $j=0$ the sum of the $c_{wr}$ over $r$ is one, so $B>0$. The last probability calculation cancels the factor $F_{wr}$ in the expectation. On a fixed ballot we obtain exactly~\eqref{eq:multiplier} for each consistent transcript and zero otherwise. This proves the claims for the mean. Finally
\[
 B\le t(8e)^D (N/D)^t,\qquad
 \log t\le D,\quad \log(8e)\le4,\quad t\log(N/D)\le tN/D\le D .
\]
Only the restricted answers on the chosen blocks are needed. Inequalities~\eqref{eq:blocks} respect the budget even for unequal block sizes.
\end{proof}

\lab{Accuracy and stability.}
For one event sum the coordinates of $Y$ in it. This has absolute value at most $B$ and bias at most $\eta$. Averaging $O(B^2/\epsilon^2)$ independent copies suffices by the variance bound. For the full vector, if $\bar Y$ is the mean of $a$ independent observations, then
\[
 \E\|\bar Y-\E Y\|_2^2\le B^2/a,\qquad
 \E\|\bar Y-\E Y\|_1\le B\sqrt{n^t/a}.
\]
Use $a$ a sufficiently large constant times $B^2n^t/\epsilon^2$ and apply Markov's inequality. Clip negative entries to zero and normalize. Clipping does not increase $\Lone$ distance from $P$ and normalization adds at most that distance. At zero total choose an arbitrary probability vector, valid since the clipped distance is then one. Together with $\eta=\epsilon/8$ these give the upper bounds in Theorem~\ref{th:sample}, since $\log(1/\epsilon)\le R$.

If each restricted-answer law, including aborts, instead has TV error at most $\tau$, the signed mean incurs additional $\Lone$ error at most $2B\tau$. This follows by coupling the inputs to the same draw of the index and the set. We next give a converse to such stability.

\section{The sampling obstruction}\label{sec:mask}

\subsection{A hidden set of pairs}

Use $H=\lfloor(n-1)/2\rfloor$ pairs and a pivot as in Section~\ref{sec:lower}. The target asks for the first $t$ eligible names in order. Pair identities, eligibility and slot pairs are public. Choose an absolute constant $\alpha>0$, sufficiently small, and set
\[
                  h=\left\lfloor\alpha(n/k)^2 L\right\rfloor .
\]
In~\eqref{eq:regime} choose $c$ small enough and $C$ large enough that $8L\le h\le H$. This is possible since $(n/k)^2L$ lies between $L/c^2$ and $n/C^2$. Lemma~\ref{lem:bits} gives laws on $h$ bits with gap $>2\epsilon$ and agreement on fewer than
\[
                         d_*=\lceil c_0\sqrt{hL}\rceil
\]
bits, for a sufficiently small absolute $c_0>0$ independent of $\alpha$.

Use the random-coordinate method of Huang and Viola \cite{hv}. Independently for each ballot, choose a uniform $h$-subset of pairs. Place the $h$ bits there in increasing index order and set all other bits to zero. The pivot's inclusion probability keeps the entire gap. A set of $k$ names touches at most $k$ pairs. Conditional on the subset, the whole observed position vector has the same law on both sides unless at least $d_*$ touched pairs are hidden. Even revealing the subset \emph{after} the queried names are fixed would preserve the following bound. For any fixed choice of names the local TV distance is at most
\begin{equation}\label{eq:rare}
 \binom{k}{d_*}(h/H)^{d_*}
 \le\left(\frac{e k h}{H d_*}\right)^{d_*}
 \le 2^{-d_*}=\exp(-\Omega(R)).
\end{equation}
Indeed each specified $d_*$-set is hidden with probability $\binom{h}{d_*}/\binom{H}{d_*}\le(h/H)^{d_*}$. Use the union bound and $k\sqrt h/(H\sqrt L)\le3\sqrt\alpha$, choosing $\alpha$ after $c_0$.

In particular the two exact systems of local tables are exponentially close in maximum local TV, despite the gap in the target. For sampling, condition on a common history and use the same random seed for the analyst. Couple the next responses maximally on the common query. After $a$ observations the two data histories differ with probability at most $a2^{-d_*}$. Estimation with success at least $2/3$ on both sides gives, by thresholding at the midpoint, a test whose acceptance probabilities differ by at least $1/3$. This proves the first lower bound. The proof would fail if the analyst could learn the hidden set before choosing the names.

\subsection{The cost of reporting the whole law}\label{sec:output}

For the top $t$ on the full field there are $M=(n)_t=n(n-1)\cdots(n-t+1)$ answers. Complete each answer to a ranking by a fixed convention. Any distribution on these answers is now possible, and even full rankings give only ordinary samples from it.

Choose a uniform random support of size $s_0=\lfloor M/8\rfloor$ and sample uniformly from it. After at most $s_0/10$ draws the observed labels have true mass at most $1/10$. Conditional on the samples the remaining support is uniform among unseen labels, since every compatible support has the same likelihood. The expected mass assigned by any predictor to that remaining support is at most $s_0/(M-s_0/10)$. For TV error at most $1/4$ this mass must be at least $9/10-1/4$. Markov's inequality rules out success probability $2/3$. Thus $\Omega(M)$ samples are necessary for large $M$. In~\eqref{eq:regime}, $t\le n/2$ and $\log M=\Theta(t\log n)$. Taking the larger of the two lower bounds, which can use different policies, finishes Theorem~\ref{th:sample}.

\section{Exact identification at zero error}\label{sec:cutoff}

We now require equality of distributions. The cost of full precision depends strongly on the type of rank table. Both the upper bound and a matching example have a simple interpretation in terms of gaps between the proposed winners.

\begin{theorem}[Exact sequence cutoff]\label{th:seq}
To recover every $t$-question transcript law exactly, the necessary and sufficient relative order is $n$ and the necessary and sufficient absolute order is
\begin{equation}\label{eq:seq}
                 k_{\rm seq}=n-\max\{1,\lceil(n-t)/(t+1)\rceil\}.
\end{equation}
Fixed nested menus attain the absolute lower bound. The relative lower bound needs only one question.
\end{theorem}

For one question the absolute cutoff is $\lceil n/2\rceil$. It reaches $n-1$ at $t=\lceil(n-1)/2\rceil$. The witnesses below use rational probabilities and so give pairs of equally large finite electorates.

\begin{proof}
\emph{Relative order.} Let $d=n-1$. From $d$ bits put the rivals with one-bits before a pivot in increasing index order, and the rivals with zero-bits after it in decreasing order. Compare uniform even and odd parity. A proper set containing the pivot misses a bit, hence has the same relative order law. Without the pivot, toggling bit $d$ changes no comparison. The pivot wins on the full menu only on the all-zero pattern. The same construction on any menu of size $s\ge2$, with outsiders last, gives a relative cutoff $s$ for every nonempty ordered top list on it.

\emph{Absolute upper bound.} Fix a proposed transcript of offered names. Its menus are fixed along this path. Split the event by the ballot order of the $w$ distinct proposed winners. Check all constraints among those winners. Every other name must follow the last, in this ballot order, of the winners whose menus include it. It is unrestricted if there is no such winner. There are $w+1$ classes, determined without the actual positions once the order is specified.

Inspect the winners and all names outside a largest class of nonwinners. The unoccupied slots must belong to that class. Whether all satisfy its common condition is now known. This costs at most $n-\lceil(n-w)/(w+1)\rceil$ names. Use $w\le t$ and the fact that any $n-1$ positions determine the whole ranking.

\emph{Alternating assignments.} Partition names into columns and give each column an equally large set of slots. Permute within columns independently and uniformly. Condition on the product of the signs of the permutations being positive or negative. With $b<n$ columns both signs have probability $1/2$. A table of order below $n-b$ leaves at least two unobserved names in one column. Interchanging these names reverses the sign while preserving the observation. Thus a nonzero alternating sum of an event suffices to show that order $n-b$ is necessary.

\emph{Enough names for all the gaps.} Suppose $n\ge2t+1$. Write $n-t=q(t+1)+r$ with $q\ge1$ and $0\le r<t+1$. Begin with a column of $2t+1$ names. Its intended order is
\[
                 z_0,\ w_1,\ z_1,\ w_2,\ z_2,\ \ldots,\ w_t,\ z_t .
\]
Give $z_j$ type $j$. Add $q-1$ columns with one name of each type $0,\ldots,t$, and, if $r>0$, one column with types $0,\ldots,r-1$. Insert the slot of type $j$ in each new column just after $z_j$, resolving multiple insertions arbitrarily. These labels describe the slot order before the permutations. There are $\lceil(n-t)/(t+1)\rceil$ columns.

Menu $i$ consists of $w_i,\ldots,w_t$ and every name of type $j\ge i$. The desired answers $(w_1,\ldots,w_t)$ require just that the $w_i$ occur in order and every type-$j$ name with $j>0$ follow $w_j$. Type zero is unrestricted.

Fix the slots of the ordered $w_i$. They define $t+1$ gaps, including both ends. If two remaining first-column slots are in the same gap, swap their occupants. This preserves the event and cancels opposite signs. For a noncancelling placement there must be one remaining first-column slot in each gap. This forces the intended slots of the $w_i$. Every column now has one remaining slot in each of an initial sequence of gaps. Within a column, gap zero can take only type zero. Gap one must then take type one, and so on. Exactly the intended assignment survives cancellation.

\emph{Fewer names.} For odd $n<2t+1$ use $(n-1)/2$ questions as above and pad by repeating the last menu. For even $n=2u\le2t$ take one column in the intended order $w_1,z_1,\ldots,w_u,z_u$ with no type zero. The same menus force the first gap empty. Two remaining slots in any other gap cancel, so exactly the intended order contributes. Pad to length $t$ as before.
\end{proof}

\lab{An example with two questions.}
For $n=6$, let the first column have slots $(1,3,4,5,6)$ and the second just slot $2$. The intended order is $z_0,z'_0,w_1,z_1,w_2,z_2$. Ask first on $\{w_1,w_2,z_1,z_2\}$ and then on $\{w_2,z_2\}$. The two populations of 60 ballots agree on all 20 three-name position tables. Each individual answer has the same law in both populations, by the one-question cutoff. The linked answer $(w_1,w_2)$ occurs eight times on one side and seven on the other.

For one menu and a \emph{specified} ordered list length, the precise cutoff can be smaller. Appendix~\ref{sec:lists} gives the classification, including the parity exceptions.

\section{Decisions and future elections}\label{sec:decisions}

Two applications separate the cost of making a decision from the cost of reporting a distribution. The first asks for a name with high approval support. The second asks who will win when new voters are drawn. In both, the menu is fixed before the data are collected and the bounds are worst case over menus. The upper bounds use only small-submenu lists, or just favorites when $t=1$. The lower bounds permit absolute positions.

\subsection{Choosing a name with high support}

Each voter approves the first $t$ names in the chosen menu, which has size at least $t$. Write $p_i$ for the probability of approving $i$ and define the regret of selecting $\hat\imath$ to be $\max_i p_i-p_{\hat\imath}$. At $t=1$ these are Plurality shares after withdrawals.

\begin{theorem}[Support regret]\label{th:regret}
For $1\le t\le n/100$ and $0<\epsilon\le1/100$ the order of exact tables required for expected regret at most $\epsilon$ is $\Theta(K(n,L))$. In~\eqref{eq:regime}, allowing changes in the absolute constants, the number of samples required for regret at most $\epsilon$ with probability $2/3$ is $\exp(\Theta(nL/k))$.
\end{theorem}

\begin{proof}
With exact data estimate the list law to TV error $\epsilon/2$ and maximize the estimated shares. For samples, use Proposition~\ref{prop:draw} and give the signed weight of a kept list to all $t$ names on it. Each coordinate has bias at most $\epsilon/8$ and the squared Euclidean norm of one observation is at most $tB^2$. Thus $O(tB^2/\epsilon^2)$ samples suffice to control the Euclidean fluctuation of the mean to $\epsilon/4$ with probability at least $2/3$. This controls all coordinates and fits the claimed exponential bound.

For necessity, reserve two contenders $x,y$ and $40t$ eligible fillers. Use $H'=\lfloor(n-40t-2)/2\rfloor$ pairs, one eligible name per pair. Make the hard ballots of Section~\ref{sec:lower} or~\ref{sec:mask} with pivot $x$, taking the approximation parameter there to be $10\epsilon$. Put $y$ and the fillers last. There is room for the threshold since $H'\ge29t$. The sample construction still applies since $H'=\Theta(n)$ and $t+\log(1/(10\epsilon))=\Theta(L)$. Randomly permute the assignment of bits to pairs afresh, independently with the same law on both sides. The agreement or local TV bound persists by conditioning. Each eligible bit name has approval probability at most $t/H'$ by symmetry. Let $u_0<u_1$ be the two approval probabilities of $x$, so $u_1-u_0>20\epsilon$.

Use the following mixture, completing the approval sets in the last two rows to rankings by a common convention.
\begin{center}
\begin{tabular}{@{}cl@{}}
\toprule
Weight & Approvals on side $i$\\\midrule
$1/4$ & First $t$ eligible names on a hard ballot from side $i$\\
$1/4$ & $y$ with probability $(u_0+u_1)/2$, remaining spots filled uniformly from fillers\\
$1/2$ & One of $x,y$ uniformly, plus $t-1$ uniform fillers\\
\bottomrule
\end{tabular}
\end{center}
Both contenders have share at least $1/4$ and all other names have share at most $\max(t/H',1/40)<1/10$. The lead switches sides with magnitude $(u_1-u_0)/8>2\epsilon$. Below the exact lower bound the tables agree, so the sum of the two expected regrets of any common lottery is at least the lead. With sampled data success identifies the side, and~\eqref{eq:rare} with the same coupling proves necessity.
\end{proof}

\subsection{Predicting a fresh Plurality election}

Now $v\ge1$ independent voters will vote for their favorites from the same menu. Resolve ties uniformly. The target is the \emph{winner distribution} of that future election. The voters observed in training are independent of the future voters and drawn from the same ranking law.

\begin{theorem}[Future winner]\label{th:future}
Put $L_v=\log(v/\epsilon)$ with $0<\epsilon\le10^{-3}$. Exact data of order $\Theta(K(n,L_v))$ are necessary and sufficient for TV error $\epsilon$. For $C\sqrt{nL_v}\le k\le cn$ with suitable constants the log sample complexity at success probability $2/3$ is
\[
\begin{array}{ll}
 \Theta(nL_v/k) &\text{for additive error $\epsilon$ on all coordinates simultaneously},\\
 \Theta(nL_v/k+\log n)&\text{for TV error $\epsilon$ on the whole law}.
\end{array}
\]
The first lower bound needs just one specified coordinate.
\end{theorem}

\begin{proof}
\emph{Upper bounds.} Given the favorite shares one can compute the winner law by a finite multinomial sum. Coupling each future vote shows that TV error $\epsilon/v$ on the shares gives TV error at most $\epsilon$ on the outcome. Apply Theorems~\ref{th:exact} and~\ref{th:sample} with one question.

To estimate every coordinate without paying for the full vector, write $Q_i(p)$ for the chance that $i$ wins with shares $p$. Then
\begin{equation}\label{eq:lipschitz}
                  |Q_i(p)-Q_i(p')|\le v^{3/2}\|p-p'\|_2 .
\end{equation}
Replace one vote law at a time. With the other $v-1$ votes fixed, let $g(j)$ be the win probability of $i$ if the replaced vote goes to $j$. Subtract the value for a new, previously absent rival. This leaves the pairing with $p-p'$ unchanged. The resulting vector has entries of magnitude at most one and is supported on $i$ and at most $v-1$ other names. Cauchy--Schwarz gives~\eqref{eq:lipschitz}.

Use Proposition~\ref{prop:draw} with one choice and bias at most $\epsilon/(4v^2)$. The Euclidean bias is no larger. With $O(B^2v^4/\epsilon^2)$ observations the Euclidean fluctuation is at most $\epsilon/(2v^2)$ with probability $2/3$. Project the mean onto the probability simplex in Euclidean distance. This cannot increase its distance from the true shares. Apply~\eqref{eq:lipschitz} simultaneously to all names. The logarithm of the sample bound is $O(nL_v/k)$ since $1+\log(4v^2/\epsilon)=\Theta(L_v)$. The signed observations enter only through a share estimate.

\emph{Two close elections.} Use contenders $x,y$ and $H'=\lfloor(n-2)/2\rfloor$ pairs as before, with one eligible name per pair. Use the pivot construction for one question at $\delta=200\epsilon/\sqrt v\le1/5$, randomly permuting the assignment to pairs. Here $1+\log(1/\delta)=\Theta(L_v)$ uniformly. Denote the two pivot shares by $u_1>u_0$, with $\Delta=u_1-u_0>2\delta$. Use either $x$ or $y$ as the pivot, placing the other last. This works for sufficiently large $n$, and bounded fields for the exact lower bound are covered by two deterministic winners.

In population $+$ use the hard law with pivot $x$ and index 1 with weight $1/16$, and that with pivot $y$ and index 0 with weight $1/16$. In population $-$ interchange the indices. Fill the remaining $7/8$ identically, split equally between $x$ and $y$. All other shares coincide under the two populations. The combined share $s$ of the contenders is also common and at least $7/8$. Conditional on support for one of them, the chance of $x$ is
\[
                           1/2\ \pm\ \Delta/(32s).
\]
The exact agreement or local TV estimate is preserved by the mixture.

Condition on $q$ votes going to the pair and the identities of the other votes. This conditioning has the same law in both populations. Increasing the conditional chance of $x$ can only help it. With probability at least $1/2$ we have $q\ge3v/4$ by Markov's inequality on $v-q$. In that case no other name can tie for the lead. The conditional probability of an $x$ win is the majority function $G_q(p)$ on $q$ independent votes for $x$ with probability $p$, with half credit at equality.

For $|p-1/2|\le1/(10\sqrt q)$,
\[
                             G_q'(p)\ge\sqrt q/4.
\]
Indeed $G_{2j}=G_{2j-1}$ by deleting a uniform vote, and differentiating the binomial sum gives $G'_{2j-1}=(2j-1)\binom{2j-2}{j-1}(p(1-p))^{j-1}$. At $1/2$ use $\binom{2a}a/4^a\ge1/(2\sqrt a)$ for $a\ge1$, by induction using the ratio $(2a+1)/(2a+2)$. Treat $j=1$ directly. Over the interval the derivative is at least $1-4(j-1)/(100q)$ times its central value by Bernoulli's inequality. These bounds imply the displayed estimate for odd and even $q$.

Integrate over the common central portion of the interval between the two parameters. Averaging over the conditioning, the gap in the win probabilities of $x$ is at least
\[
              \frac14\min\left\{\frac{\sqrt{3v/4}\,\Delta}{32},\frac1{10}\right\}
                       >2\epsilon .
\]
This proves both exact and sampled lower bounds for one coordinate as in Sections~\ref{sec:lower} and~\ref{sec:mask}.

\emph{Output cost.} Finally take the full field and a uniform favorite law on a random support as in Section~\ref{sec:output}, completing each favorite to the same fixed order of the remaining names regardless of support. Symmetry makes the future winner law uniform on that very support for every $v$. Even full ballots therefore require $\Omega(n)$ observations for the stated TV guarantee. This supplies the remaining $\log n$ term.
\end{proof}

\section{Scope, open problems and verification}\label{sec:scope}

The sample bounds leave two natural questions. First, when $k$ is a large fraction of $n$, what is the precise cost of missing the other names? Our lower bound uses $k\le cn$ with small $c$. At $k=n$, a specified event can be read on each complete ballot and estimated with $O(1/\epsilon^2)$ observations regardless of the number of questions. Second, what budget is needed for a single collection of samples to serve many policies chosen after the sample? Our sampler is tailored to the target.

The upper bounds permit a direct calculation from many small tables, with no efficiency claim about enumerating them. The finite formulas in the appendices concern identification of distributions. Neither the application to decisions nor the simulation of a new election implies recovery of the entire ranking law.

\lab{Provenance.}
OpenAI Codex, working under Joshua Nunley's direction, developed the mathematical arguments, drafted the text and produced the code and checks. The encoding and the weighted polynomial calculation build on earlier unpublished work in this project on predicting sequences of minima. The complete arguments used here are given above. The comparison with earlier small-slate and Boolean results is in Section~\ref{sec:prior}.

\lab{Which claims are checked.}
The \href{https://github.com/joshnunley/linked-choices/tree/v1.0.0}{companion} uses Lean 4 and exact arithmetic tests. In the polynomial proofs the code uses $t$ for the number of questions minus one, so its weight is $\binom{j+t}{t}$. The proofs construct the orthogonal polynomials by a raising recurrence, identify their scaled values with those of Section~\ref{sec:hahn} on the full grid, and prove the coefficient bound of Lemma~\ref{lem:coeff} on the same integer nodes using overlapping interpolation intervals. In Lean, \texttt{Linked.restricted\_upper} proves the restricted-answer upper bound in Theorem~\ref{th:exact}, including the rounded degree and the option to read all names. The result \texttt{Linked.table\_diameter} compares two populations with identical tables. The proof of \texttt{Linked.one\_voter\_budget} includes the block partition, the budget in names and the mean and magnitude bounds of Proposition~\ref{prop:draw}.

For the converse, Lean checks the passage from a signed witness to laws, the paired positions, the random embedding and the adaptive testing estimate. The rank and slot interpretations, probability estimates for repeated draws, approximate degree and duality inputs, full lower bounds, sample orders, exact cutoffs and election applications rely on the written proofs. The companion also checks the six-name predictor directly. Exact tests on selected instances compare three constructions of the polynomial data and check the span calculations through seven names.

\appendix
\section{Exact order for an ordered top list}\label{sec:lists}

Fix a menu of size $s$ and ask for its first $t$ names in order, $1\le t\le s$. Write $a=s-t$ for remaining menu members, $b=n-s$ for outsiders and $p=\min(a,b)$.

\begin{theorem}[Top-list cutoff]\label{th:list}
The least absolute order is $t+p$, except that it is $t+p-1$ if any row of the following table applies. The saving is never counted twice.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Condition & Additional requirement\\\midrule
$a=b=0$ & None\\
$a=0$ & $t=1$ or ($b=1$ and $t$ odd)\\
$a=b\ge1$ & $t=2$ or ($a=1$ and $t$ even)\\
\bottomrule
\end{tabular}
\end{center}
\end{theorem}

For a favorite with $s\ge2$ this gives $\min(s,n-s+1)$. For instance, when $n=10$ the worst menu for a top-two list takes five linked positions, whereas two fixed nested questions can require seven by Theorem~\ref{th:seq}.

\begin{proof}
Fix the event $E$ that the list is $W=(w_1,\ldots,w_t)$. Denote the remaining menu names by $A$ and the outsiders by $B$.

\emph{Upper bounds.} Inspect $W$ with all of $A$ or with all of $B$. In the second case all leftover slots must follow $w_t$. A full ranking takes only $n-1$ positions and a singleton menu needs none.

When $n$ is even, the order of $n-1$ specified candidates is determined in law by absolute tables of order $n-2$. Indeed the signed difference between two laws agreeing on those tables changes sign under any transposition of two names, by fixing all the others. It is therefore proportional to the full permutation sign. The $n$ insertions of the omitted name into any given order have alternating signs that cancel. This gives the saving for $a=0,b=1$ with $t$ odd and for $a=b=1$ with $t$ even. In the latter case $E$ specifies the entire menu order.

For $t=2$ and $a=b=p\ge1$, split according to $w_2$ at position $j+2$, $0\le j\le p$. For $j<p$, require $w_1$ before it and sum over all $j$-subsets of outsiders also before it. This fills all earlier slots and costs $2+j\le p+1$ names. For $j=p$, require just that every member of $A$ follow $w_2$. These names fill all later slots, so $w_1$ automatically precedes $w_2$.

\emph{Lower bounds.} Use alternating assignments as in Theorem~\ref{th:seq}. A column of size $d$ contributes $d-1$ to the lower bound provided the alternating sum of $E$ is nonzero. Leave unmentioned names in singleton columns at the end. For $p\ge1$, whenever we use fewer than $p$ matched pairs of $A,B$ names, put each unused pair in a column with one slot before the construction and one after it. Only the outsider can go first on $E$, so each pair contributes one without cancellation. We specify the other columns below.

\begin{enumerate}
\item \emph{No outsider.} With $a>0$, place $W$ and one member of $A$ in a single column, forcing its entire order. With $a=0$, $W$ alone gives $t-1$.

\item \emph{No remaining menu member and $b>0$.} The event fixes $W$'s order, giving $t-1$ (the zero bound is trivial). If $t$ is even, add one outsider to this column. Its $t+1$ possible insertions have alternating sum of magnitude one. If $t\ge3$ is odd and $b\ge2$, put $w_1$ with one outsider in a column with first and last slots around a second column consisting of $w_2,\ldots,w_t$ and another outsider. The first slot must be $w_1$, and the inner column has an odd number of possible insertions. This gives $t$.

\item \emph{$p\ge1$ and $t$ odd.} Put $W$, one $A$ name and one $B$ name in one column. The menu order is fixed. The outsider has $t+2$ possible insertion positions, an odd number. The remaining pairs bring the bound to $t+p$.

\item \emph{$p\ge1$ and $t$ even.} Fix $w_1$ first in the construction and apply the preceding case to $t-1$, giving $t+p-1$. When $a\ne b$, instead place $w_1$ and a surplus name from the larger class in a column bracketing the preceding case's main column. This forces $w_1$ earlier, giving $t+p$.

\item \emph{$a=b=p\ge2$ and even $t\ge4$.} Use columns $C=(w_1,A_1,B_1)$ and $D=(w_2,\ldots,w_t,A_2,B_2)$ with slot pattern
\[
                        C\ D^{\,t-1}\ C\ D^2\ C .
\]
Fix the assignment in $D$. If the middle $C$ slot follows $w_t$, $w_1$ must be first in $C$, and the two possible orders of $A_1,B_1$ cancel. Otherwise $w_t$ must occupy the first of the last two $D$ slots, leaving the second for $A_2$. The early $D$ slots contain $w_2$, since $t\ge4$. So $C$ must read $w_1,B_1,A_1$. In the early $D$ slots, $B_2$ has $t-1$ possible insertions among $w_2,\ldots,w_{t-1}$. This odd number gives a nonzero sum. With $p-2$ other pairs the bound is $t+p$.
\end{enumerate}
These cases attain all the upper bounds.
\end{proof}

\section{Exact transfer shares in a small electorate}\label{sec:finite}

A bound on the size of the population can make exact prediction substantially cheaper. Here $H$ bounds the support size of a ranking law, or is the number of equally weighted ballots, allowing repetitions. We seek the favorite shares on every menu. This is a population restriction, quite different from drawing $H$ fresh training examples from an unknown law.

\begin{theorem}[Finite electorates]\label{th:finite}
Put $h=1+\lfloor\log_2 H\rfloor$ for $H\ge1$. For either interpretation of $H$, the minimum relative order is $\min(n,h+1)$. Winner shares on all menus up to that size give the same cutoff. The minimum absolute order is
\[
 \begin{cases}
  \min(h,r), & n=2r,\\
  \min(h,r), & n=2r+1,\ H<3\cdot2^{r-1},\\
  r+1, & n=2r+1,\ H\ge3\cdot2^{r-1}.
 \end{cases}
\]
\end{theorem}

For example, at eleven names, the absolute cutoff rises from five to six between 47 and 48 ballots. For 1,000 voters and 100 names, the orders are ten for absolute tables and eleven for relative tables or small-menu shares. The counting argument below is related to the minimum volume of trades \cite{hwang}, also used in the finite-population analysis of \cite{joint}. For recovery from noisy higher-order marginals see De, O'Donnell and Servedio~\cite{perm}.

\begin{proof}
\emph{Sparse marginals.} For two different laws on a finite vector choose a smallest coordinate set on which the marginals differ, of size $d$. Choose an atom of this marginal with nonzero difference. Replace each selected coordinate by the bit that it matches the corresponding entry of the atom. All proper marginals agree but the all-ones probabilities differ by $c\ne0$. Inclusion-exclusion gives signed difference $(-1)^{d-j}c$ at every pattern with $j$ ones. Each side needs at least $2^{d-1}$ distinct points. Thus $d\le h$ under our support bound.

Applied to the vector of positions, this recovers even the whole ranking law at order $h$ when $h\le n$. For a proposed winner take its victories over each rival as bits. The probabilities of all-ones events on up to $h$ bits are its shares on menus up to size $h+1$. They determine the corresponding marginals by inclusion-exclusion. Apply the sparse argument for each proposed winner. For absolute positions we may also use the one-question bound of Theorem~\ref{th:seq}.

\emph{Relative sharpness.} Use $d=\min(n-1,h)$ rivals and the pivot parity construction of Theorem~\ref{th:seq} with remaining names last. Both sides use $2^{d-1}$ ballots. All relative tables of order $d$ agree, yet one pivot share differs. Throughout this proof we can add identical ballots to both sides to reach any larger prescribed electorate size.

\emph{Absolute sharpness through the paired range.} Use $d=\min(r,h)$ pairs of a menu name and an outside twin. Eligible name $i$ occupies slot $i$ if active and slot $d+i$ otherwise. Compare uniform opposite parities of the activation bits. For $d\ge2$ the last eligible name wins precisely when it alone is active, since in the all-inactive case the first eligible name wins. Fewer than $d$ inspected names miss a pair. For $d=1$ simply swap two names on the full menu. Fix surplus names at the bottom.

\emph{The extra step for odd $n$.} Suppose $n=2r+1$ and two distinct laws agree on the absolute $r$-tables. Cancel common mass pointwise. If a name occupies three or more different positions on the remaining signed support, restrict the signed difference separately to each of three such positions. Each restriction is nonzero, has total zero and annihilates tables on up to $r-1$ further names. By the sparse argument, each positive part needs at least $2^{r-1}$ atoms. The same holds if a slot has three possible occupants, since fixing its occupant is again a one-name condition. In either case we need at least $3\cdot2^{r-1}$ positive atoms in total.

Otherwise the bipartite graph joining names to slots they occupy on the signed support has maximum degree two. Its components are isolated edges or even cycles. A longer path could not use all its edges in perfect matchings, since it has at most one such matching. Each cycle admits exactly two matchings, so inspecting one name per cycle identifies the ballot on the signed support. There are at most $r$ cycles. This contradicts agreement at order $r$ and proves the upper bound below the threshold.

For equality put $r-1$ pairs around a central triple of two eligible names $x,y$ and an outsider. All early pair slots precede the triple, and all late pair slots follow it. Split assignments by the product of the signs of the pairs and the triple. Each side has $3\cdot2^{r-1}$ ballots. Any $r$ inspected names miss a pair or see at most one member of the triple, so a sign reversal preserves the inspection. Yet $x$ wins precisely if all pairs are inactive and $x$ precedes $y$. The three possible insertions of the outsider have alternating sum of magnitude one. The counts of $x$ victories therefore differ by one, including at $n=3$.
\end{proof}

\end{document}